\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Bounded strips for Wythoff games with deleted diagonals},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91A46, 11B83},
  pdfkeywords={Wythoff Nim, Grundy values, discrepancy, complementary sequences}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{samplecount}{3644}{%
  \ifstrequal{#1}{samplecut}{5462}{%
  \textbf{[MISSING VAL: #1]}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{samplecount}{three thousand six hundred forty-four}{%
  \ifstrequal{#1}{samplecut}{five thousand four hundred sixty-two}{%
  \textbf{[MISSING WORD: #1]}}}%
}

\title[Bounded strips for Wythoff games with deleted...]{Bounded strips for Wythoff games with deleted diagonals}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $21$ of $21$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/bounded-strips-wythoff-games-deleted-diagonals}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We study Wythoff games on blocks of side $2^k$ with allowed XOR labels on each signed diagonal and infinitely many labels in each direction. Fix two slopes greater than one, measured as larger coordinate over smaller. For any fixed Grundy value and finitely many extra positive jumps in block units, the blocks lie in bounded strips exactly when two rescaled label counts sum to the identity up to bounded error, in both orientations. Separate count errors can be unbounded even for cold positions lying exactly on the rays. On the full board, among nondecreasing nonnegative integer budgets for jump counts, bounded budgets guarantee bounded distance for cold positions and sublinear budgets guarantee slope convergence. Each condition is necessary for its guarantee over all permitted jump sets. Companion page and archive: \url{https://mathdiscoveries.org/results/bounded-strips-wythoff-games-deleted-diagonals}.
\end{abstract}

\maketitle

\section{Which diagonals matter?}\label{sec:board}
Counting the remaining diagonals separately misses a board whose losing positions lie exactly on two lines. We show how to recover an exact test by counting both signs at different scales. First, we bound the number of labels that can remain vacant when a row passes them. Second, we use the way the two sides share rows to turn this rank bound into a bound on displacement. Our reduction is restricted to power-of-two spacings since it uses the binary digits of both remainders.

Write $\mathbb N=\{0,1,\ldots\}$ and $h=2^k$ for $k\in\mathbb N$. For each $e\in\mathbb Z$ choose $L_e\subseteq\{0,\ldots,h-1\}$. Keep the position
\[
 (x,y)=(hi+r,hj+t),\qquad 0\le r,t<h,
\]
precisely when the bitwise exclusive or $c=r\oplus t$ belongs to $L_{j-i}$. Here $i,j,r,t$ belong to $\mathbb N$. Row $i$ and column $j$ refer to the first and second block indices respectively. An ordinary diagonal move may cross a hole. The full board keeps every label. A move lowers either coordinate alone by any positive amount, subtracts $(hu,hu)$ for any positive integer $u$, or subtracts $(hu,hv)$ for $(u,v)\in J$, where $J$ is any set of ordered pairs of positive integers. Only the destination must remain on the board. In normal play a position has value equal to the least nonnegative integer absent from its followers' values. Value zero means cold, or losing for the next player.

Fix a value $g\in\mathbb N$. A block $(i,j)$ belongs to level $g$ if it contains such a position. Put $a=\min(i,j)$ and $b=\max(i,j)$. Its side is $+$ for $i\le j$ and $-$ for $j\le i$, including equality on both sides. An occupied label $(e,c)$ records a block with $j-i=e$ and value $g$ at remainder label $c$. We count blocks, even when several positions realize that label.

For $s\in\{+,-\}$ and real $x,R\ge0$ put
\[
 Q_s(x)=\sum_{0\le e<x}|L_{se}|,\quad
 M(R)=\#\{(u,v)\in J:\max(u,v)\le R\}.
\]
Here $e$ runs through integers. Assume throughout that \emph{both} counts $Q_s$ tend to infinity. Choose real $\lambda_s>1$, one for each side. Define
\[
 \begin{aligned}
 p_s&=\lambda_s-1,& q_s&=1-1/\lambda_s,\\
 \Lambda&=\lambda_+\lambda_-,&
 \alpha_s&=\frac{q_{-s}}{1-1/\Lambda},\\
 \mu_s&=\alpha_s/p_s,&\beta_s&=\alpha_s/\lambda_s.
 \end{aligned}
\]
Then $\alpha_s+\beta_{-s}=1$, $0<\alpha_s<1$ and $1/\beta_s=1/\alpha_s+1/\mu_s$. Write $l=\min_s\lambda_s$ and $m=\min_s\mu_s$. Our test uses
\[
 C_s(t)=Q_s(p_st)+Q_{-s}(q_{-s}t)-t,\quad
 \Gamma=\sup_{s,\,t\ge0}|C_s(t)|
\]
with real $t$. A strip bound means $|b-\lambda_s a|\le K$ for every block of the specified level on both sides, for one finite $K$.

\begin{theorem}[Two counts]\label{thm:criterion}
For finite $J$, level $g$ has a strip bound if and only if $\Gamma<\infty$.
\end{theorem}
\begin{proposition}\label{thm:upper}
For each $h$ and pair of slopes there is a common $C'$ such that for every board as above with $\Gamma<\infty$, finite $J$ and every $g$, one can take $K=C'(1+g+|J|+\Gamma)$.
\end{proposition}
\begin{proposition}\label{thm:lower}
Conversely, for finite $J$ any strip bound $K$ gives $\Gamma\le4K/(l-1)+h+3$.
\end{proposition}
\begin{corollary}\label{thm:independent}
For fixed board and slopes the existence of a bound is equivalent for any two levels and any two finite jump sets.
\end{corollary}
At row $t$, an ideal plus point has difference $p_+t$ and an ideal minus point has difference $q_-t$. The test counts both contributions. Its sufficiency requires control of skipped labels even when the separate errors grow.

The two propositions, proved below, imply the theorem and its corollary. The width can depend on level and moves.

\subsection{Earlier results}
On the full board with $h=1$ and no jumps, Wythoff's formula $(\lfloor n\varphi\rfloor,\lfloor n\varphi^2\rfloor)$ for the cold pairs, where $\varphi=(1+\sqrt5)/2$, gives occupancy, the strip and an answer to every rational linear inequality. It is recalled in~\cite{auto,cell,dual,rational,modular,queens,splyth,sieve,block,imit,sponge,rooks}. Blass and Fraenkel have occupancy at every level there, as recalled in~\cite{splyth}. Nivasch~\cite{niv} proves diagonal occupancy and bounded displacement from the classical Beatty pairs at every level. We adapt his counting of vacant diagonals. For cold positions Larsson and W\"astlund~\cite{mah} prove the strip for the two knight moves, a result also recalled in~\cite{vector}. Their Conjecture~4.1 in the extended preprint asks for the strip for one symmetric pair. That preprint treats the pair $(2,3),(3,2)$ as well and asks about finite additions, including whether one can decide if some cold position satisfies a given linear inequality (Question~2). For all finite sets of positive jumps at spacing one, including asymmetric sets, our full-board estimate answers the strip question and Theorem~\ref{thm:decision} answers Question~2 with rational coefficients. Mignoty, Renard, Rigo and Whiteland~\cite{auto} prove statements about variants automatically once a finite automaton recognizes the candidate positions. We assume no automaton. Goldberg and Fraenkel~\cite{pattern} study when cold positions that form complementary Beatty sequences are preserved. We compared that work from its abstract only.

For cold positions at $h=1$ without jumps, several works give occupancy and the strip on particular boards with deleted diagonals. Coordinates may need a common shift. Renard and Rigo~\cite{term} let play end at the positions with $x+y\le\ell$, where $\ell\ge1$. These terminal positions are cold too. Subtracting $\ell+1$ from both coordinates of every other cold position gives exactly the cold positions of the board with the differences $|e|\le\ell$ deleted. For $\ell=2$ this also follows from~\cite{hofst}. Hu, Sleator and Tsin~\cite{alter} prescribe finitely many outcomes and obtain asymptotic agreement after translation. Their proof gives the strip whenever finitely many signed differences are deleted. To see this, prescribe the outcomes in a large box as on the deleted board, with one extra cold position on each deleted diagonal in a row and a column that the box already uses. Dekking, Shallit and Sloane~\cite{queens} place greedy queens along a square spiral on $\mathbb Z^2$. Up to quarter turns about the origin these are the points $(X_n,Y_n)$ of the first quadrant, in their notation. These points and their reflections $(Y_n,X_n)$ are the cold positions when exactly the differences zero and $\pm M_n$ are kept, where $M_n=Y_n-X_n$. Their bounds give the strip, with the Tribonacci constant as slope. The cold positions of Splythoff Nim~\cite{splyth}, with the smaller pile first, are the same points $(X_n,Y_n)$. Cloitre's sieve~\cite{sieve} on the numbers $aj+b$ with $j\ge1$, where $a\ge2$ and $0\le b<a$, splits the indices $j$ into survivors $\sigma_1<\sigma_2<\cdots$ and deletions $\delta_1<\delta_2<\cdots$. When exactly the differences $\pm(\delta_n-\sigma_n)$ are kept, the cold positions are $(\sigma_n-1,\delta_n-1)$ and their reflections. His theorem gives the slope $(a+\sqrt{a^2+4a})/2$ and his recursion the strip. A single board of slope $2\varphi$ follows from~\cite{fib}. On all these boards the separate count errors are bounded, so Corollary~\ref{thm:bounded} covers them.

Without jumps the cold blocks at every $h$ form, by Section~\ref{sec:rank}, the greedy difference permutation of Hegarty and Larsson~\cite{heg} after shifting both coordinates by one. Difference $e$ has multiplicity $|L_e|$. Their Proposition~3.1 then gives occupancy. When both signed densities exist and are positive, their Theorem~3.3 gives the limiting slopes. In their symmetric normalization these densities are $\mu_s/2$. Their Proposition~3.4 states a symmetric converse and omits the proof. Fraenkel and Peled~\cite{mex} relate approximate linearity of two strictly increasing complementary sequences meeting at zero to that of their indexed difference. With \eqref{eq:rank}, their Theorem~4.3 implies Corollary~\ref{thm:bounded} for cold positions when $h=1$, there are no jumps and the board is symmetric and keeps its main diagonal. With jumps or at positive levels the larger coordinates need not increase. Larsson~\cite{beatty} and Kay and Polanco~\cite{relax} obtain exact Beatty pairs for other rules. For irrational complementary slopes $\alpha<\beta$ with $\beta>3$, the pairs $(\lfloor n\alpha\rfloor,\lfloor n\beta\rfloor)$ and their reflections are also the cold positions at $h=1$ without jumps when exactly their signed differences are kept.

For cold play without deletions or jumps the strip and its slope are known at every power-of-two spacing. By Section~\ref{sec:rank} the cold blocks are the cold positions of the game called $(h,1)$-Wythoff Nim in~\cite{imit}. Hegarty's appendix there proves, for every integer $h\ge1$, that these stay within a bounded distance of the lines of slope $(1+\sqrt{1+4h^2})/(2h)$ and its reciprocal (the corollary to its main theorem). More generally, keep all labels on the differences divisible by a fixed $m$ and delete all others. The cold blocks are then the cold positions of $(h,m)$-Wythoff Nim, for which the same paper quotes linear bounds from a thesis of Hadad. At $h=1$ these are the generalized Wythoff games, whose exact pairs are recalled in~\cite{auto,splyth,relax,remote}. These results concern cold positions without jumps. Aggarwal, Geller, Sadhuka and Yu~\cite{grid} describe the cold pairs at power-of-two spacings. Put into the proof of Theorem~\ref{thm:forward}, their differences also give the slope and a bounded distance. We do not use their algorithm. Duch\^ene and Gravier~\cite{geo} give the spacing-two case. Carter's draft~\cite{carter} derives a bounded distance from it (Theorem~2). It conjectures that counting conditions forcing the cold positions near lines survive every change of a finite set of added moves (Conjecture~3). At power-of-two spacings, for added moves whose entries are positive multiples of $h$, we prove the bounded distance but do not treat those counting conditions. The asymptotic slope proposed in~\cite{grid} for every spacing follows in this range from Hegarty's appendix, and again from our estimate. The separate finite square count at spacing $47$~\cite{square} lies outside this range. Ho's greedy queens~\cite{ho} also exclude antidiagonals, which would require opposite changes in the two coordinates.

\section{From moves to ranks}\label{sec:rank}
\subsection{One value for each label}
Assign a value $v(i,j,c)$ to each allowed triple in order of $i+j$, then of $c$. Take the least excluded value among all triples in earlier blocks of that row or column, earlier triples on the same signed diagonal with the same $c$, allowed jump predecessors with the same $c$, and smaller labels in the same block. This last rule makes the values in one block distinct.

This recursion computes the actual value. Indeed, fix the remainder of one coordinate. Varying the other over an earlier block visits each label once since XOR permutes the $k$-bit words. Scaled moves preserve both remainders. Within the block, a decrease cannot keep $c$ and can reach every $c'<c$. At the highest bit where $c,c'$ differ, exactly one remainder has a one. XOR that remainder with $c\oplus c'$ to lower it. Any reachable larger label has a different assigned value by distinctness, so it cannot change the least excluded value. Induction on $x+y$ proves the assertion. In particular a level triple realizes $g$ in every actual row of its block. On the square $\max(i,j)\le T$ only the $M(T)$ jumps in that square matter, by the same recursion.

On any one level, a row, a column and a signed label each occur at most once, since a repetition would give a move or violate distinctness. Each thus has at most $g$ triples of value below $g$. A triple of value different from $g$ either has lower value or sees $g$ among the four classes of predecessors.

If row $i$ misses $g$, count its triples with $i\le j<T$. At most $g$ have lower value, at most $hi$ see an earlier column occupant, and at most $i$ see an earlier diagonal occupant. Each jump accounts for at most one triple since its earlier row is fixed. Therefore
\[
 Q_+(T-i)\le g+(h+1)i+M(T).
\]
This fails eventually for finite $J$, also for $M(T)=o(T)$ when both counts have positive lower density. Transposition exchanges the signs, transposes $J$ and preserves $M$. Thus in either case each row and column meets the level exactly once.

\subsection{How far can a label be passed?}
For now $J$ is finite. Write $B=g+|J|$. Work on the plus side, ordering points by increasing row $a_n$ from index zero, with column $b_n$ and difference $d_n=b_n-a_n$. The other side follows by transposition. Call an allowed label $(e,c)$, $c\in L_e$, with $e\ge0$ vacant before $R$ if it is unused in rows below $R$.

For a label vacant before $R$ at most $B$ points have $a_n<R$ and $b_n\ge R+e$. To see this, move the cut from zero to $R$. A net increase at step $r$ requires a point of row $r$ beyond $r+e$ and no earlier point in column $r+e$. The triple $(r,r+e,c)$ then has lower value or sees $g$ by a jump. Lower values cost at most $g$ steps on this label. Each jump leads to one fixed signed label $(e+u-v,c)$, hence accounts for at most one step.

At row $a_n$ there are at most $(h+1)B$ still vacant labels with $e<d_n$. Indeed the corresponding triples can have lower value or use jumps at most $B$ times in this row. Otherwise an earlier point blocks column $a_n+e$. Apply the cut bound at the least vacant difference among these labels. At most $B$ such columns occur, with at most $h$ labels apiece. In particular $Q_+(d_n)\le n+(h+1)B$.

In any interval of $u\ge1$ consecutive columns choose a point of largest difference $d_*$ if one exists. For the $z$ earlier points there, the positive row gaps from it are distinct and the nonnegative difference gaps have multiplicity at most $h$. Their sums are respectively at least $z(z+1)/2$ and $z^2/(2h)-z/2$, the latter by filling each integer $h$ times from zero. The sum of both is at most $z(u-1)-z(z-1)/2$ since the column gaps are distinct. Thus $z<2hu/(2h+1)$. The chosen point and later ties cost at most $h$ and later smaller differences cost at most $(h+1)B$ by vacancy. Applying this column bound on the opposite side, at least
\[
 u/(2h+1)-(h+1)B-h
\]
rows of any interval of length $u$ contain plus points. In particular there are infinitely many.

If $d_m=e+\delta$ with $\delta>0$ and $(e,c)$ is vacant before $a_m+\delta+1$, look at the next $\delta$ rows. At most $(h+1)B$ plus points have smaller difference than $d_m$. The rest cross the cut at $a_m+\delta+1$ for $(e,c)$ and number at most $B$. Consequently
\[
 \delta\le K_*=(2h+1)((2h+3)B+h).
\]
For any vacant label before $R$, earlier points of difference below $e$ number at most $Q_+(e)$ and ties at most $h-1$. Of the rest at most $B$ cross the cut, and those falling short have $a_m+\delta<R$, hence contribute at most $hK_*$. Put
\[
 R_0=B+hK_*+h-1,\qquad c_h=1+h(2h+1)(2h+3).
\]
Taking the label of point $n$ at $R=a_n$ gives on either side
\begin{equation}\label{eq:rank}
 |n-Q_s(d_n)|\le R_0\le c_h(1+B).
\end{equation}
A permanently vacant label would bound the number of earlier points by $Q_s(e)+R_0$ for all $R$, a contradiction. This proves the following statement, including the common diagonal.
\begin{theorem}[Occupancy]\label{thm:occupancy}
For finite $J$, each level occupies each allowed signed label in exactly one block.
\end{theorem}

\section{The two strip estimates}\label{sec:bounds}
Let $A_s(t)$ and $P_s(t)$ count respectively $a_n<t$ and $b_n<t$ on side $s$. When every row and column meets the level, counting rows for $+$ and columns for $-$ gives, for real $t\ge0$,
\begin{equation}\label{eq:balance}
 \lceil t\rceil\le A_s(t)+P_{-s}(t)\le\lceil t\rceil+h.
\end{equation}
Only the at most $h$ common diagonal points can count twice.

\subsection{A bound using separate counts}
For integer $T\ge0$ let $\Delta(T)$ be the maximum of $|Q_s(D)-\mu_sD|$ over both signs and integers $0\le D\le T$.
\begin{theorem}\label{thm:forward}
For arbitrary $J$, each level-$g$ block of side $s$ satisfies
\[
 \begin{aligned}
 |b-\lambda_s a|&\le C(1+g+M(b)+\Delta(b)),\\
 C&=\frac{(c_h+h+1)(2l-1)}{(l-1)m}.
 \end{aligned}
\]
\end{theorem}
\begin{proof}
First take $J$ finite. Put $E=R_0+\Delta(T)$ and let $H$ be the largest $|A_s(t)-\alpha_s t|$ over both signs and integer $0\le t\le T$. Suppress $s$. Whenever $a_n,d_n<t$ we have $|n-\alpha a_n|\le H$ and $|n-\mu d_n|\le E$ by \eqref{eq:rank}. Adding the two coordinate estimates gives
\[
 |\beta b_n-n|\le H/\lambda+E.
\]
This applies if $b_n<t$. Conversely if $0\le n<\beta t-H/\lambda-E$, then $n<\alpha t-H\le A(t)$, as $\alpha t-H>0$. Also $d_n\ge t$ would give $n\ge Q(t)-R_0\ge\mu t-E$, impossible since $\mu>\beta$. Thus the same estimate applies and $b_n<t$. Counting integer indices gives $|P(t)-\beta t|\le H/\lambda+E+1$.

By \eqref{eq:balance}, $H\le H/l+E+h+1$. Take $T=b_n$ and use $\alpha=\mu(\lambda-1)$ to get $|b_n-\lambda a_n|\le(E+H)/m$. The first inequality gives $E+H\le(E+h+1)(2l-1)/(l-1)$, and \eqref{eq:rank} gives $E+h+1\le(c_h+h+1)(1+g+|J|+\Delta(T))$. This is the stated bound with $|J|$ in place of $M(b)$. Truncation at $b$ now proves the assertion for every $J$.
\end{proof}
\begin{corollary}\label{thm:bounded}
For finite $J$, bounded $Q_s(D)-\mu_s D$ for both signs implies a strip bound at every fixed level.
\end{corollary}

\subsection{Necessity of the combined test}
By occupancy $Q_s(x)$ counts $d_n<x$. If $|b_n-\lambda_s a_n|\le K$, a disagreement between the tests $d_n<p_st$ and $a_n<t$ puts $a_n$ in $[t-K/p_s,t+K/p_s)$. Likewise $|d_n-q_sb_n|\le K/\lambda_s$ gives the same interval for $b_n$ when testing $d_n<q_st$ against $b_n<t$. Both coordinates are separately distinct, so either count changes by at most $2K/p_s+1$. Apply these replacements to opposite signs in \eqref{eq:balance}. The ceiling costs at most one, giving Proposition~\ref{thm:lower}.

\subsection{Sufficiency despite cancellation}
Assume $\Gamma<\infty$ and put $G=1+\Gamma$. For $\Psi_s(t)=Q_s(p_st)-\alpha_st$ we have
\[
 C_s(t)=\Psi_s(t)+\Psi_{-s}(t/\lambda_{-s}).
\]
Subtract the opposite identity at $t/\lambda_{-s}$ to obtain $|\Psi_s(t)-\Psi_s(t/\Lambda)|\le2\Gamma$. For two arguments a distance $u$ apart, divide both by $\Lambda$ repeatedly until their distance is at most $G$. Each division costs at most $4\Gamma$. At the last step at most $h(p_sG+1)$ labels separate the thresholds. Thus the oscillation is at most
\[
 h(p_sG+1)+G+4G(1+\log_\Lambda\max(1,u/G)).
\]
Since $\log_\Lambda z-\epsilon z$ is bounded above on $z\ge1$ for every $\epsilon>0$, this is at most $\alpha_s u/3+D$ for $D=dG$, with $d>0$ depending only on $h$ and the slopes. Rescaling yields, for $x\ge x'\ge0$ and $v=x-x'$,
\begin{equation}\label{eq:local}
 \tfrac23\mu_s v-D\le Q_s(x)-Q_s(x')
 \le\tfrac43\mu_s v+D .
\end{equation}

Fix a real $T\ge0$. Let $H$ be the supremum of $|A_s(t)-Q_s(p_st)|$ for both signs and $0\le t\le T$. It is finite by the bounds on multiplicities. Suppress $s$ again. Set $y=qt$, $N=Q(y)$, $\theta=2/(\lambda+1)$ and $U=\theta H+R_0+D$. For $0\le t\le T$ we claim
\begin{equation}\label{eq:contract}
 |P(t)-N|\le U+1.
\end{equation}
Indeed, write $z=pa_n-y$, $w=d_n-y$, so $b_n-t=z/p+w$. Suppose $b_n<t$ and $n\ge N+U$. Then $Q(pa_n)\ge n-H$ and $Q(d_n)\ge n-R_0$. By \eqref{eq:local},
\[
 z\ge-\frac{3}{2\mu}(H-U+D)_+,\qquad
 w\ge\frac{3}{4\mu}\theta H,
\]
where $x_+=\max(x,0)$. Since $2(1-\theta)=p\theta$, this gives $b_n\ge t$, a contradiction.

Conversely suppose $0\le n<N-U$. First $a_n<t$. Otherwise $Q(\lambda y)\le A(t)+H<N-U+H$. By \eqref{eq:local} this forces $2\mu p y/3<H-U+D$. But $U<N\le4\mu y/3+D$, giving $p(U-D)/2<H-U+D$, impossible by the choice of $U$. Now $Q(pa_n)\le n+H$ and $Q(d_n)\le n+R_0$. The same interval bounds yield
\[
 z\le\frac{3}{2\mu}(H-U+D)_+,\qquad
 w<-\frac{3}{4\mu}\theta H .
\]
Thus $b_n<t$. Counting indices proves \eqref{eq:contract}.

By \eqref{eq:balance} and the definition of $\Gamma$,
\[
 H\le 2H/(l+1)+R_0+D+\Gamma+h+2.
\]
The coefficient is strictly below one since $l>1$. Thus $H\le(l+1)(R_0+D+\Gamma+h+2)/(l-1)$ independently of $T$. At $T=a_n$ we have $|Q_s(d_n)-Q_s(p_sa_n)|\le R_0+H$. The lower bound in \eqref{eq:local} now gives $|b_n-\lambda_sa_n|\le3(R_0+H+D)/(2m)$. This proves Proposition~\ref{thm:upper} with the asserted uniform dependence.

\subsection{Exact lines with unbounded count errors}
\begin{proposition}\label{thm:even}
Let $h=1$, $J=\varnothing$, $g=0$ and both slopes be two. Keep difference zero and both signs of $E=\{n\ge1:v_2(n)\text{ is even}\}$, where $v_2$ is the exponent of two. Both counts diverge, $\mu_s=2/3$ and every cold block satisfies $b=2a$, yet each absolute count error is unbounded.
\end{proposition}
The same cold positions occur in the base-two game in Section~5 of~\cite{auto}, which has more moves and the full board. Label counts are not considered there.
\begin{proof}
The cold set consists precisely of the origin and $(a,2a),(2a,a)$ for $a\in E$. Indeed $E$ and $2E$ partition the positive integers, giving one point per row and column and distinct signed differences. No two communicate. From a present point outside this set with $0<x<y$, lower $y$ to $x/2$ if $x\in2E$, or to $2x$ if $x\in E$ and $y>2x$. Otherwise $e=y-x<x$ belongs to $E$ and one can move diagonally to $(e,2e)$. Axes and the main diagonal reach the origin. Reflection completes the argument.

Write $c(n)=|E\cap[1,n]|$. Splitting off odd numbers gives $c(n)=\lceil n/2\rceil+c(\lfloor n/4\rfloor)$. For $x_j=(4^j-1)/3$, $x_0=0$ and $x_j=4x_{j-1}+1$ for $j\ge1$. Induction gives $c(x_j)=2x_j/3+j/3$. Hence
\[
 Q_s(x_j+1)-\tfrac23(x_j+1)=(j+1)/3.
\]
For a finite check, direct enumeration below $\val{samplecut}$ counts $\val{samplecount}$ labels on one side. For real $t>0$ the sum $Q_+(t)+Q_-(t/2)$ counts the rows below $t$ through the two exact rays. Only row zero is repeated, so the sum equals $\lceil t\rceil+1$, or $t+1$ at integers. This explains the cancellation despite the drift at the thresholds $x_j+1$. The zero difference supplies the extra unit in $Q_s$. The slope formula gives $\mu_s=2/3$.
\end{proof}

\section{Larger errors}\label{sec:errors}
Write $E_s(D)=Q_s(D)-\mu_sD$. Limits of counts use integer arguments tending to infinity. Block errors refer to both sides as $a$ tends to infinity at fixed level. A bound of order $F(a)$ holds with one constant for every such block, including $a=0$.
\begin{theorem}\label{thm:sublinear}
For finite $J$, $E_s(D)=o(D)$ on both sides if and only if $b=\lambda_sa+o(a)$ on both sides.
\end{theorem}
Call $F:\mathbb N\to\mathbb R$ admissible if it is nondecreasing, at least one, $F(T)=o(T)$ and $F(2T)=O(F(T))$.
\begin{theorem}\label{thm:errorf}
Let $F$ be admissible and $M(T)=O(F(T))$. If both $E_s(D)=O(F(D))$, every row and column meets level $g$ and $b=\lambda_sa+O(F(a))$ on both sides.
\end{theorem}
\begin{theorem}\label{thm:errorc}
Under the same conditions on $F,M$, suppose also
\[
 \sum_{j\ge0:\,\Lambda^j\le T} F(\lceil T/\Lambda^j\rceil)=O(F(T)).
\]
If every row and column meets level $g$ and both block errors are $O(F(a))$, then $E_s(D)=O(F(D))$ for each sign.
\end{theorem}
\begin{proposition}\label{thm:power}
For every real $0<c<1$, $F(T)=\max(1,T)^c$ is admissible and satisfies this sum condition for every $\Lambda>1$.
\end{proposition}
Indeed doubling costs at most $2^c$ and the sum for $T\ge1$ is at most $2^cT^c/(1-\Lambda^{-c})$.
\begin{proposition}\label{thm:failure}
For $F=1$ the converse without the sum condition fails on the board of Proposition~\ref{thm:even} with its specified jumps, slopes and level.
\end{proposition}
Here $F$ is admissible, $M=0$, both counts diverge, the level meets every row and column, and the strip error is zero while neither count error is bounded.

\subsection{Proof of the transfers}
In the forward directions $\Delta(T)=o(T)$ or $O(F(T))$, respectively, by taking running maxima and absorbing any fixed initial segment. In both cases $Q_s(T)/T\to\mu_s>0$ and $M(T)=o(T)$, so every row and column meets the level. Theorem~\ref{thm:forward} gives $|b-\lambda_s a|=o(b)$, hence $b\le2\lambda_s a$ for large $b$ and the error is $o(a)$. In the second case the bound is $O(F(b))$. For large $b$ this is $O(F(a))$ by repeated doubling. Bounded $b$ cost a constant factor since $F\ge1$.

For either converse, each side has infinitely many points. Otherwise eventually each row would map to a strictly smaller column, forcing the first $n+1$ rows into the first $n$ columns for large $n$, or the transposed contradiction. For a point at $b_n$ truncate the jumps there. Its index is unchanged since in each earlier row $i<a_n$ the existence of an occupant strictly below column $i$ is decided inside the square, and rows are complete in both games. Thus \eqref{eq:rank} applies with $B=g+M(b_n)$. Choose a common nondecreasing envelope $\phi(t)\ge1$ for the strip and rank errors at $a_n\le t$. In the first case take their running maximum with one, which is $o(t)$. In the second take a sufficiently large multiple of $F(\lceil t\rceil)$ using $b_n=O(a_n+1)$ and doubling.

Put $U_s(t)=A_s(t)-\alpha_st$. Disagreement between $b_n<t$ and $\lambda_sa_n<t$ requires $a_n<t$ and $|\lambda_sa_n-t|\le\phi(t)$. Hence $|P_s(t)-A_s(t/\lambda_s)|\le2\phi(t)+1$. Apply \eqref{eq:balance} and subtract the opposite relation at $t/\lambda_{-s}$ to get
\[
 |U_s(t)-U_s(t/\Lambda)|\le4\phi(t)+2h+4.
\]
Iterating down to $t\le1$, where $|U_s(t)|\le1$, gives the nondecreasing bound
\[
 V(t)=1+\sum_{\Lambda^j<t,\ j\ge0}(4\phi(t/\Lambda^j)+2h+4).
\]
This is $o(t)$ in the first case by bounding $\phi(u)\le\epsilon u+O_\epsilon(1)$ and summing the geometric series, then letting $\epsilon$ decrease to zero. In the second it is $O(F(\lceil t\rceil))$ by the sum hypothesis. Since $n=A_s(a_n)$,
\[
 |E_s(d_n)|\le V(a_n)+(1+\mu_s)\phi(a_n).
\]

To interpolate at integer $D$, put $x=D/p_s$, $y=2x$, $u=2V(y)/\alpha_s+1$. Every half-open subinterval of $[0,y]$ of length $u$ has a point $a_n$ since $A_s$ increases by at least $\alpha_s u-2V(y)>0$. For large $D$, $u+\phi(y)/p_s\le x$. Take such intervals ending at $x-\phi(y)/p_s$ and starting at $x+\phi(y)/p_s$. Their differences bracket $D$ within $2\phi(y)+p_su$. Monotonicity of $Q_s$ bounds $|E_s(D)|$ by a constant times $V(y)+\phi(y)$, the required order.

\section{How many jumps can the full board tolerate?}\label{sec:full}
\begin{proposition}\label{thm:slope}
The only slopes with $\mu_+=\mu_-=h$ are
\[
 \lambda_+=\lambda_-=\lambda=\frac{1+\sqrt{1+4h^2}}{2h}>1 .
\]
On the full board they give $\Delta(T)=0$ for every $T$.
\end{proposition}
Indeed $\alpha_s=h(\lambda_s-1)$ and $\beta_{-s}=h(1-1/\lambda_{-s})$ sum to one, so $h(\lambda_s-1/\lambda_{-s})=1$ on both sides. Subtracting gives $(\lambda_+-\lambda_-)(1-1/\Lambda)=0$. The positive root of $h\lambda^2-\lambda-h=0$ gives $\mu_s=\lambda/(\lambda^2-1)=h$, as required since $Q_s(D)=hD$. The radicand is strictly between consecutive squares $(2h)^2$ and $(2h+1)^2$. Thus $\lambda$ is irrational and $\lambda-1>1/(2h)$.

For the next four statements take the full board and any nondecreasing $f:\mathbb N\to\mathbb N$. Require $M(R)\le f(R)$ for every integer $R\ge0$. Distance means Euclidean distance to the union of $y=\lambda x$ and $x=\lambda y$. Slope means larger coordinate divided by smaller as the latter tends to infinity.
\begin{theorem}\label{thm:budget}
Every such $J$ gives bounded distances for cold positions if and only if $f$ is bounded.
\end{theorem}
\begin{theorem}\label{thm:limit}
Every such $J$ gives convergence of cold slopes to $\lambda$ if and only if $f(R)=o(R)$.
\end{theorem}
\begin{theorem}\label{thm:violate}
For unbounded $f$, a single symmetric $J$ within the budget has unbounded distances at every level.
\end{theorem}
\begin{theorem}\label{thm:violate2}
If $f(R)$ is not $o(R)$, a single symmetric $J$ within the budget fails slope convergence to $\lambda$ at every level.
\end{theorem}
For comparison, Larsson~\cite{gdwn,split,gsplit} proves nonconvergence and splitting for cold positions at spacing one with all positive multiples of $(1,2)$ and $(2,1)$, at a cost of $2\lfloor R/2\rfloor$ jumps through radius $R$. The jumps with $|u-v|=1$ cost $2(\lfloor R\rfloor-1)$ for $R\ge1$ and give the slope $1+\sqrt2$, by the generalized Wythoff games recalled in~\cite{auto,splyth,relax,remote}. Our construction adapts to the budget. The universal quantifier over $J$ is essential, as the linearly many positive diagonal jumps duplicate legal moves.

\subsection{Proof of the four assertions}
Write $X=\min(x,y)$, $Y=\max(x,y)$. Remainders give
\[
 |(Y-\lambda X)-h(b-\lambda a)|\le\lambda(h-1).
\]
A bounded budget gives finite $J$. At every level a sublinear one gives $|b-\lambda a|=o(b)$ by Theorem~\ref{thm:forward}, hence $b=O(a)$ for large $a$.

For the converse constructions visit every $g$ infinitely often, for instance in the order $0;0,1;0,1,2;\ldots$. Start with no jumps. At a visit let $J_0$ be the current finite symmetric set. For each $0\le c<h$ let $(p_c,p_c,c)$ be the unique level-$g$ triple on label $(0,c)$. Choose a new integer $R$ exceeding every earlier witness coordinate and earlier radius, with
\[
 R>4h\max_c p_c,\qquad f(R)\ge\max(4|J_0|,8h).
\]
Take it large enough that the row lower bound in Section~\ref{sec:rank} for $R+1$ rows exceeds $h$. In the non-sublinear case fix $0<\epsilon\le1$ with $f(R)\ge\epsilon R$ infinitely often and restrict to these radii. Monotonicity and unboundedness allow both choices.

Some $i\in[2R,3R]$ has its occupant strictly above the diagonal since at most $h$ lie on it. Set $w=\lfloor\min(f(R),R)/(16h)\rfloor$. Add all vectors
\[
 (i-p_c,j-p_c),\qquad |j-\lambda i|\le w,
\]
for integer $j$ and every $c$, and their transposes. Each displayed vector has positive first entry and $j-p_c>i$ since $w\le i/(32h)$, $p_c<i/(8h)$ and $\lambda-1>1/(2h)$. Thus the square through $i$ is unchanged. The new row occupant still lies above the diagonal. Inside the proposed window it could jump to the preserved diagonal occupant of its own label, which is impossible. Hence its column $j_1$ has $|j_1-\lambda i|>w$.

Retain this block as a witness. Later moves leave its square unchanged. At most $2h(2w+1)\le f(R)/2$ vectors were added, so the new total is at most $f(R)$. Before the first radius the count vanishes and between successive radii only moves added up to the earlier stage can contribute. Thus the union satisfies every budget constraint.

For each $g$ the selected widths tend to infinity. At its witnesses $Y-\lambda X$ is unbounded in absolute value and $\lambda Y-X\ge(\lambda-1)Y$ tends to infinity, so distances are unbounded. In the second construction $w\ge\epsilon i/(48h)-1$. Divide $|Y-\lambda X|\ge hw-\lambda(h-1)$ by $X<h(i+1)$ for large $i$. The absolute slope error there eventually exceeds $\epsilon/(50h)$ at each level. This proves both violations and, at $g=0$, both equivalences.

\subsection{A finite decision procedure}
\begin{theorem}\label{thm:decision}
On the full board one computable function of $k$, a finite list of positive jump pairs, $g$ and a Boolean combination of rational linear inequalities in $x,y$ decides existence of a satisfying level-$g$ position.
\end{theorem}
\begin{proof}
Use postfix formulas with rational coefficients given by numerator and positive denominator. Compute a rational $D$ above $hC(1+g+|J|)+\lambda(h-1)$, so $|Y-\lambda X|\le D$. For a nonconstant atom $ux+vy\le z$ or $ux+vy<z$, irrationality gives $\sigma=u+v\lambda\ne0$. On $x\le y$ the sign of $ux+vy-z$ equals that of $\sigma$ once $x>(|z|+|v|D)/|\sigma|$. Swap $u,v$ for the other side. Interval refinement determines both signs and a rational $T\ge0$ above all thresholds. Constant atoms are immediate.

If either eventual Boolean value is true, infinitely many blocks on that strict side give witnesses by the row bound. Otherwise any witness has $X\le T$ and $Y\le\lambda T+D$. Round a rational upper bound up and compute all values in this finite square in increasing coordinate sum.
\end{proof}

\subsection{Unequal slopes}
\begin{proposition}\label{thm:half}
At $h=1$ keep the nonpositive and the positive even differences. Both label counts diverge. The slopes $\lambda_+=1+2/\sqrt3$ and $\lambda_-=\sqrt3$ exceed one, give $\mu_+=1/2$, $\mu_-=1$ and satisfy $\Delta(T)\le1/2$ for every $T$.
\end{proposition}
Indeed $Q_+(D)=\lceil D/2\rceil$ and $Q_-(D)=D$. Substitution gives $\Lambda=2+\sqrt3$, $\alpha_+=1/\sqrt3$ and $\alpha_-=\sqrt3-1$.

\begin{theorem}[Collected statement]\label{thm:all}
Under the respective hypotheses of each statement, the occupancy, strip estimates and criterion, error transfers and counterexamples, full-board conclusions, decision procedure and unequal-slope example above hold jointly.
\end{theorem}
The Lean comparison lists it with the other twenty.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals} ($360$ declarations axiom-checked in the sealed snapshot, plus $62$ generated lemmas; $370$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $21$ of $21$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $21$ of $21$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 21/21 exact (automated check only). Witnesses (BoundedStripsWythoffGamesDeletedDiagonals/axioms.out): 15 of 15 selected binder-inhabitation checks and 2 selected standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($44$ definitions ($6$ core + $38$ supporting), $21$ theorem signatures), $15$ of $15$ selected binder-inhabitation checks and $2$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/bounded-strips-wythoff-games-deleted-diagonals}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:criterion}: Two counts & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}exact\_\allowbreak{}criterion} \\
Proposition~\ref{thm:upper}: Uniform strip width from combined discrepancy & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}exact\_\allowbreak{}criterion\_\allowbreak{}upper} \\
Proposition~\ref{thm:lower}: A common strip width gives the stated explicit bound on combined discrepancy. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}exact\_\allowbreak{}criterion\_\allowbreak{}lower} \\
Corollary~\ref{thm:independent}: The strip property is independent of the level and finite jump set. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}exact\_\allowbreak{}criterion\_\allowbreak{}independent} \\
Theorem~\ref{thm:occupancy}: Occupancy & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}occupancy} \\
Theorem~\ref{thm:forward}: Uniform forward bound in terms of level, local jump count and separate label discrepancy. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}forward\_\allowbreak{}estimate} \\
Corollary~\ref{thm:bounded}: Bounded separate discrepancies imply bounded strips for finite jump sets. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}bounded\_\allowbreak{}error\_\allowbreak{}forward} \\
Proposition~\ref{thm:even}: The valuation board has exact cold rays and unbounded separate discrepancies on both sides. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}bounded\_\allowbreak{}error\_\allowbreak{}converse\_\allowbreak{}fails} \\
Theorem~\ref{thm:sublinear}: For finite jump sets sublinear errors in both counts and both strips are equivalent. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}sublinear\_\allowbreak{}error\_\allowbreak{}iff} \\
Theorem~\ref{thm:errorf}: The count error bound implies complete rows and columns and the matching strip order. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}general\_\allowbreak{}error\_\allowbreak{}forward} \\
Theorem~\ref{thm:errorc}: The matching count bound follows under summability, complete rows and columns and the strip bound. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}general\_\allowbreak{}error\_\allowbreak{}converse} \\
Proposition~\ref{thm:power}: Power errors satisfy the summability condition & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}power\_\allowbreak{}error\_\allowbreak{}admissible} \\
Proposition~\ref{thm:failure}: Constant error on the valuation board disproves the converse without summability. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}general\_\allowbreak{}error\_\allowbreak{}converse\_\allowbreak{}fails} \\
Proposition~\ref{thm:slope}: The full-board slopes are uniquely determined by the two densities and give zero integer discrepancy. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}full\_\allowbreak{}board\_\allowbreak{}slopes} \\
Theorem~\ref{thm:budget}: Bounded budgets and bounded distance on the full board & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}full\_\allowbreak{}board\_\allowbreak{}bounded\_\allowbreak{}iff} \\
Theorem~\ref{thm:limit}: Sublinear budgets characterize universal convergence of cold slopes to the full-board slope. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}full\_\allowbreak{}board\_\allowbreak{}slopes\_\allowbreak{}iff} \\
Theorem~\ref{thm:violate}: One symmetric set within an unbounded budget violates bounded distance at every level. & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}full\_\allowbreak{}board\_\allowbreak{}bounded\_\allowbreak{}violation} \\
Theorem~\ref{thm:violate2}: Failure of slope convergence at every level & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}full\_\allowbreak{}board\_\allowbreak{}slopes\_\allowbreak{}violation} \\
Theorem~\ref{thm:decision}: Deciding rational linear conditions on a prescribed full-board level & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}level\_\allowbreak{}formula\_\allowbreak{}decidable} \\
Proposition~\ref{thm:half}: Unequal slopes for the board with even positive differences & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}half\_\allowbreak{}board\_\allowbreak{}example} \\*
Theorem~\ref{thm:all}: Collected statement & Lean Kernel & \texttt{Bounded\penalty1000{}Strips\penalty1000{}Wythoff\penalty1000{}Games\penalty1000{}Deleted\penalty1000{}Diagonals.\allowbreak{}wythoff\_\allowbreak{}strip\_\allowbreak{}theorem} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Data availability and use of AI}
The accompanying Lean library contains the proofs. The calculation in \texttt{compute.py} checks a finite illustration of the valuation example. The proof uses the recurrence for all indices. AI systems generated and checked the manuscript and formalization. No human mathematician has yet refereed the proof.

\end{document}